\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=29.5mm,top=27mm,bottom=27mm,headsep=6mm]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs,xcolor,tikz,enumitem,flafter}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{123D5C}
\definecolor{accent}{HTML}{006358}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Leandre Rutz},pdftitle={Bermond's conjecture on Hamilton decompositions of Cartesian products},
 pdfsubject={Bermond's conjecture for finite simple undirected graphs},
 pdfkeywords={Hamilton decomposition, Cartesian product, graph theory, Lean 4}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\cp}{\mathbin{\square}}
\newcommand{\A}{\mathsf{A}}
\newcommand{\B}{\mathsf{B}}
\newcommand{\D}{\mathsf{D}}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\phase}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,
                     topsep=4pt,parsep=0pt}
\title[Hamilton decompositions of Cartesian products]{Bermond's conjecture on\\
Hamilton decompositions of Cartesian products}
\author{Leandre Rutz}
\date{27 December 2026}

\begin{document}
\begin{abstract}
We give a complete proof of Jean-Claude Bermond's 1978 conjecture on
Hamilton decompositions of Cartesian products. If the edges of two finite
simple undirected graphs partition into \(r\) and \(s\) Hamilton cycles,
respectively, with \(r,s\ge1\), then the edges of their Cartesian product
partition into \(r+s\) Hamilton cycles.
We reduce to a product with one cycle factor and construct decompositions
on three and four layers. On three layers we open cycles into spanning
paths and use the remaining edges to match the endpoints. The matching
can pair endpoints of different paths, which lets us organize exchanges
along a spanning tree. Inserting pairs of layers gives every cycle length.
The proof is self-contained and has been formalized in Lean~4.
\end{abstract}
\maketitle
\markboth{Leandre Rutz}{Hamilton decompositions of Cartesian products}

\section{Introduction}\label{sec:intro}

A Hamilton cycle visits each vertex once before returning to its start.
Can a partition into such cycles be carried from two graphs to their
Cartesian product? We consider finite simple undirected graphs.
A \emph{Hamilton
decomposition of rank \(r\)} partitions the edge set into \(r\ge1\) Hamilton
cycles. The Cartesian product \(G\cp H\) has vertex set \(V(G)\times V(H)\).
Its edges change one coordinate along an edge of the corresponding graph
and leave the other fixed.

\begin{theorem}\label{thm:main}
If \(G\) and \(H\) admit Hamilton decompositions of ranks \(r\) and \(s\),
respectively, then \(G\cp H\) admits a Hamilton decomposition of rank \(r+s\).
\end{theorem}

The number of cycles is forced by the degree. The existence assertion
is Bermond's conjecture~\cite[Conjecture~1.11]{Bermond} in the simple
graph setting.

\subsection{Reduction to a cycle}
Suppose \(r\le s\), interchanging the factors if necessary. Following
Stong~\cite[pp.~169--170]{Stong}, write \(G_1,\ldots,G_r\) for the cycles of
\(G\), and partition the cycles of \(H\) into \(r\) nonempty groups of sizes
\(s_i\), with spanning unions \(B_i\). Then
\begin{equation}\label{eq:reduction}
 E(G\cp H)=\bigsqcup_{i=1}^{r}E(G_i\cp B_i).
\end{equation}
Indeed, an edge changing its first coordinate belongs to the unique part
specified by its projection in \(G\). For the second coordinate the group
containing the projected edge of \(H\) specifies the part. Each part spans
the whole product. It suffices to partition each part into
\(s_i+1\) Hamilton cycles, since \(\sum_i(s_i+1)=r+s\).

\subsection{Earlier bounds}
Write \(m=|V(G)|\) and \(n=|V(H)|\). For \(r\le s\), Stong's
theorem~\cite[Theorem~14]{Stong} covers the product under any one of
\[
  s\le3r,\qquad r\ge3,\qquad m\text{ even},\qquad
  n\ge6\lceil s/r\rceil-3 .
\]
For \(G=C_m\), these conditions leave odd \(m\), \(s\ge4\)
and \(2s+1\le n\le6s-4\), before excluding special families. Goel~\cite[Theorem~1.1]{Goel} gives an asymptotic
result for \(s\) at least an absolute constant. His Open Problem~7.2
asks about odd \(m\) and \(8\)-regular \(H\) of order \(9\) through \(20\)
with a decomposition into four Hamilton cycles. Theorem~\ref{thm:main}
covers this case. The proof below is independent of both bounds.

\subsection{Method}
It remains to treat \(C_m\cp H\) for \(m\ge3\), where \(s\) now denotes the
rank of the current \(H\). Think of its \(m\) copies of \(H\) as layers.
On three layers one would like to cut one edge from each cycle of \(H\)
and use the deleted edges to begin a tree of exchanges, as in the
tree construction of Stong~\cite[Proposition~13]{Stong}. Requiring each
cut to serve both purposes imposes a pairing constraint. We separate them.
A change in the paths already cut lets us choose the next edge of a matching
while preserving designated edges in their original paths.

Section~\ref{sec:setup} gives the two tools common to both parities.
Sections~\ref{sec:pivot} and~\ref{sec:tree} construct the paths, matching
and tree. Sections~\ref{sec:three} and~\ref{sec:odd} use them to treat all
odd \(m\). Section~\ref{sec:even} treats even \(m\) directly. We give
explicit data for \(C_3\cp K_9\) in Section~\ref{sec:example}. The
independent selection argument is proved in Appendix~\ref{sec:array}.

\section{Layers and a choice of edges}\label{sec:setup}

Let \(V=V(H)\), and let \(H_0=C,H_1,\ldots,H_k\) be the given cycles,
where
\[
  k=s-1,\qquad n=|V|=2s+d,\qquad d\ge1 .
\]
The last inequality follows from simplicity and \(2s\)-regularity.
Write \(xy\) for the unordered edge with ends \(x,y\). The vertices over
\(x\in V\) form its \emph{column}. Edges inside a layer are horizontal.
For consecutive layers \(a,b\) modulo \(m\), call the \(n\) vertical edges
joining them the \emph{cut} \(ab\), referring to the layer order.
We call the class to which an edge is assigned its \emph{owner}.

A spanning linear forest is a union of vertex-disjoint paths covering all
vertices, with isolated vertices allowed. In a directed linear forest each
path is directed from its start to its end. An isolate is both a start
and an end.

\begin{lemma}[Insertion]\label{lem:insert}
Fix a cut in a Hamilton decomposition of \(C_m\cp H\). For each owner \(i\)
let \(S_i\) be the columns of its edges in the cut. Suppose there are
directed spanning linear forests \(T_i\) on \(V\) such that
\begin{enumerate}
\item the starts of \(T_i\) are exactly \(S_i\),
\item the end sets of the \(T_i\) partition \(V\), and
\item the undirected edge sets of the \(T_i\) partition \(E(H)\).
\end{enumerate}
Then \(C_{m+2b}\cp H\) has a Hamilton decomposition with the same number
of cycles for every integer \(b\ge0\).
\end{lemma}

\begin{proof}
Insert two layers at the cut. For each cut edge in column \(x\in S_i\),
enter the first new layer at \(x\), follow its \(T_i\)-path to its end
\(z\), cross to the second layer at \(z\), follow the path backwards to
\(x\) and leave there. Traverse this replacement in reverse if necessary.
It has exactly the old ends, including when \(x=z\). For each owner the
interiors of these replacements are disjoint and cover both new layers.
Every old cycle thus remains one spanning cycle. The two outer cuts are
partitioned by the starts and the middle cut by the ends. Horizontal
coverage in both new layers follows from~\textup{(iii)}. Either outer cut
has the original sets \(S_i\), so the operation can be repeated.
\end{proof}

\subsection{An ordered block}
Choose the starting point and direction of \(C\) and write its cyclic order as
\begin{equation}\label{eq:block}
 \bigl(\underbrace{y_0,y_1,\ldots,y_{L-1}}_{Y},\,
       \underbrace{x_k,x_{k-1},\ldots,x_1}_{X}\bigr),
 \qquad L=n-k=s+d+1\ge3 .
\end{equation}
Use \(u=y_0,\ v=y_1,\ w=y_{L-1}\). The \(Y\)-path goes from \(u\) to \(w\)
in the displayed order. The other \(u,w\)-path of \(C\) is
\[
                    U=(u,x_1,\ldots,x_k,w).
\]
For \(k=0\) it is the edge \(uw\). Thus the indices on \(X\) increase
when walking along \(U\) away from \(u\).

\begin{lemma}[Ordered selection]\label{lem:select}
There is a choice of one directed edge from each \(H_i\), \(1\le i\le k\),
with distinct tails exhausting \(X\) and distinct heads. The head of the
edge with tail \(x_j\) belongs to
\[
      \{x_{j+1},\ldots,x_k\}\ \cup\ (Y\setminus\{u,v\}).
\]
\end{lemma}

We defer the proof to Appendix~\ref{sec:array}. The key count is that for
any \(h\) of the \(k\) cycles there are at least \(2h-j\) possible heads
in row \(x_j\). One of the forbidden neighbors lies on \(C\) and so
costs nothing in the count.

Let \(F\) be the selected arcs, also viewed as an undirected edge set when
orientations are immaterial. The choice is empty for \(k=0\). Each vertex
has indegree and outdegree at most one. A directed cycle is impossible by
the order on \(X\). Hence \(F\) gives a spanning linear forest. Each
nontrivial path has all its vertices in \(X\) except its terminal vertex in
\(Y\setminus\{u,v\}\). In particular \(u\) and \(v\) are isolated.

\section{Opening cycles at a free vertex}\label{sec:pivot}

Consider a family of indexed spanning cycles on a common vertex set.
Each cycle may have one protected edge. Some protected edges may
be \emph{virtual}, with their copies distinguished by index. The union of
the ordinary edges is simple, with each ordinary edge used just once.
A virtual edge may be parallel to an ordinary edge in another cycle.
Each cycle is given by a cyclic ordering of at least three distinct
vertices. We require each protected edge to stay in its own indexed class.

At an intermediate stage the edges, including any virtual copies, are
partitioned among
\begin{enumerate}
\item the unchanged cycles that have yet to be opened,
\item one spanning path for each opened index, and
\item a matching \(M\) of ordinary unprotected edges.
\end{enumerate}
All the path endpoints are distinct and their set is \(V(M)\), the vertices
covered by \(M\). No equality of the two pairings of this set is required.
A vertex outside \(V(M)\) is \emph{free}. The initial state has no paths
and \(M=\varnothing\).

\begin{lemma}[Pivot]\label{lem:pivot}
Let \(c\) be free and let \(q\ge1\) unopened cycles be eligible. Let \(p\)
count the incidences at \(c\) of protected edges in the eligible cycles
and the current paths. For at least \(2q-p\) distinct free vertices
\(z\ne c\) there is a move opening one eligible cycle and adjoining
\(cz\) to \(M\) while preserving the stated conditions. If \(p=0\),
any specified edge at \(c\) in any eligible cycle can be the edge deleted
from that cycle.
\end{lemma}

\begin{proof}
Each old path contains \(c\) internally. For either endpoint \(b\) of that
path, let \(f(b)\) be the neighbor of \(c\) on the side towards \(b\).
Leave \(f(b)\) undefined when that edge at \(c\) is protected. The defined
values are distinct, since they come from distinct ordinary edges at \(c\).

The \(2q\) candidate starts are the incidences \(cb_0\) in eligible cycles.
Discard protected starts. The retained \(b_0\)'s are all distinct and outside
the image of \(f\), again by simplicity of the ordinary edges. From each
such \(b_0\), follow
\[
                 b_0,\quad b_1=f(b_0),\quad\ldots,\quad b_\ell
\]
while the current vertex is covered by \(M\). Discard a chain if it needs
an undefined step. The chains cannot meet or revisit a vertex, since
\(f\) is injective where defined and no start has a predecessor. Finiteness
therefore forces termination. Each undefined step spoils at most one
start. Including the protected starts, the loss is at most \(p\).
The remaining chains end at distinct free vertices \(b_\ell\ne c\).
The last edge \(cb_\ell\) is ordinary and unprotected, including when
\(\ell=0\).

Fix a surviving chain. Delete \(cb_0\) from its eligible cycle. In every
old path, remove \(c\) from the vertex list to display its two sides.
Reverse a side's list if its old outer endpoint belongs to
\(\{b_0,\ldots,b_{\ell-1}\}\), then put the sides back around \(c\).
For a step \(b_j\mapsto b_{j+1}\) this operation replaces \(cb_{j+1}\)
by \(cb_j\) and moves the outer endpoint from \(b_j\) to \(b_{j+1}\).
The internal edges of that side are unchanged as undirected edges.
Even if both sides of one path are reversed, their vertex sets remain
disjoint and the result is still a spanning path.

The changes telescope. The new path contributes ends \(c,b_0\) and the
old paths change their endpoint multiset by replacing \(b_0\) with
\(b_\ell\) when \(\ell>0\). The only newly unused edge is \(cb_\ell\).
Thus the endpoint set gains just \(c,b_\ell\), both previously free.
Adjoin \(cb_\ell\) to \(M\). All edges that changed class are ordinary
and unprotected. With \(p=0\) every start survives.
\end{proof}

\section{A matching and a tree for three layers}\label{sec:tree}

Write \(\A=01,\ \B=12,\ \D=20\) for the three cuts.
The following proposition gives all the data used on \(H\) for this base.

\begin{prop}\label{prop:tree}
There exist a matching \(M\) of size \(s\) and spanning paths
\(P_0,\ldots,P_k\) partitioning \(E(H)\setminus M\), with all endpoints
distinct and together covering \(V(M)\). There are sets of marked edges
\(J_i\subseteq E(P_i)\cap E(H_i)\) with the following properties.
\begin{enumerate}
\item \(M\cup J\) is a spanning tree, where \(J=\bigcup_{i=0}^k J_i\).
\item The edges in \(J\) have labels \(\B,\D\), with each label class
a matching.
\item For \(i>0\), \(J_i\) consists of the edge selected from \(H_i\)
in Lemma~\ref{lem:select}. Moreover \(P_0=C-a\) for some edge \(a\) of \(U\).
The \(d\) marks in \(J_0\) lie on the \(Y\)-path and alternate in label
when read in its order, ignoring unmarked edges.
\end{enumerate}
\end{prop}

\begin{proof}
Protect the chosen edge of each \(H_i\), \(i>0\). No edge of \(C\)
is protected. Start with \(M=\varnothing\) and open the cycles by
Lemma~\ref{lem:pivot}, keeping \(C\) ineligible until all the others have
been opened. We make sure that every edge added to \(M\) joins different
components of the current forest \(F\cup M\). The forest condition concerns
the \emph{last} edge of the pivot chain, whereas the requirement on
\(a\) concerns its \emph{first} edge.

\phase{Attaching the paths of \(F\)}
Let \(t\) be the number of nontrivial paths of \(F\) and put \(R=k-t\).
Call the original isolated vertices of \(F\) \emph{roots}, a designation
we retain throughout the proof. They all lie in \(Y\), including \(u\),
and there are
\[
                   n-(k+t)=d+2+R
\]
of them. Reserve \(R\) roots, including \(u\) if \(R>0\). A component
is rooted if it contains a root.

Process the nontrivial paths in any order. Pivot at the terminal \(c\)
of the next path and require a partner in a rooted component outside
the reserves. To justify this, suppose \(j<t\) paths have been processed
in this manner. The untouched paths are exactly the unrooted components,
and every vertex in them is free. There are \(q=k-j\) eligible cycles.
Each processed path had at least two vertices, so at most
\[
                    k+t-2j=2q-R
\]
vertices are unrooted. At \(c\) precisely one incidence is protected.
The pivot lemma gives at least \(2q-1\) distinct partners. Neither \(c\)
nor its neighbor on the protected edge can occur, since the final edge
is ordinary, unprotected and \(H\) is simple. Both vertices are unrooted.
At most \(2q-R-2\) partners are therefore unrooted, and at most \(R\)
others are reserved. At least one partner is admissible.

This attaches one path to a rooted component, leaving the reserves
isolated. The index opened here can differ from the index of
the protected edge at \(c\). At the end each component has exactly one root.
Each root was initially a free singleton. Attaching a path of length \(\ell\)
increased the free count by \(\ell-1\), adding \(\ell+1\) vertices and covering two.
Each nontrivial component has a free leaf in \(X\) incident with just
one protected edge, namely the initial vertex of the last path attached
to it. Thus each component has a free vertex with at most one protected
incidence. Excluding the reserves, there are \(d+2\) components and
\(d+2+R\) free vertices in total, since \(\sum(\ell-1)=k-t=R\).

\phase{Preparing the last opening}
There remain \(R\) unopened cycles other than \(C\). We open these so
as to leave either \(u\) isolated or a component whose only free vertex
is a leaf of \(F\) in \(X\).

If \(R\ge2\), minimize the number \(b\) of free vertices over nonreserved
components. Then
\[
              b\le1+\left\lfloor \frac{R}{d+2}\right\rfloor\le R-1 ,
\]
using \(d+2\ge3\), also for \(R=2\). Pivot in this component at a free
vertex with at most one protected incidence. Of at least \(2R-1\)
partners, at most \(b-1\) lie in the same component and at most \(R\)
are reserved. Choose a partner avoiding both sets. Use the other \(R-1\)
openings at reserved isolates distinct from \(u\). When \(q\ge1\) cycles
remain eligible there are \(q+1\) such reserves counting \(u\) and the
pivot. No protected edge meets the pivot. Of the \(2q\) possible partners
at most \(q\) are reserved, so one can avoid them and keep \(u\) isolated.

If \(R=1\), among the nonreserved components one has two free vertices and
\(d+1\ge2\) have one each. If any of the latter is an isolate, pivot there.
Both starts survive and one can avoid \(u\). Otherwise the sole free vertex
in each of these \(d+1\) components is a leaf of \(F\) in \(X\). Pivot
at one of them. At least one partner is available and every partner is
outside the component. If \(u\) is used, another of these components
remains untouched, with its leaf free.

If \(R=0\), all attached paths have length one and each component has just
one free vertex. If any path was attached, take the component of the last
one. Otherwise \(k=0\) and \(u\) is isolated.

\phase{Opening \(C\)}
At an isolated \(u\) we may prescribe the start \(ux_1\) if \(k>0\)
and \(uw\) if \(k=0\), since no protected incidence occurs there.
In the other case pivot at the sole free leaf just obtained. It has at
most one protected incidence and both incident edges of \(C\) lie on
\(U\). Thus at least one start survives. In both cases the partner
is outside the pivot's component and the edge \(a\) deleted from \(C\)
lies on \(U\). Since \(C\) was opened last, \(P_0=C-a\). The pivot
conditions give the claimed edge and endpoint partitions. We now have a
forest \(F\cup M\) with \(n-k-s=d+1\) components, each containing a root.

\phase{Completing the tree}
Scan the \(Y\)-path from \(u\) to \(w\). At the step \(xy=y_jy_{j+1}\)
let \(A_x\) denote the current component of \(x\). Mark and add \(xy\)
precisely when
\begin{equation}\label{eq:mark}
   y\notin A_x \quad\text{and}\quad
   A_x\text{ has no root in }\{y_{j+1},\ldots,y_{L-1}\}.
\end{equation}
Before the step, every component except possibly \(A_x\) has a root in
the suffix beginning at \(x\). This holds initially. On removing \(x\)
from the suffix only \(A_x\) can lack such a root. If \(y\in A_x\) we may
carry that exception forward. Otherwise, when \(A_x\) lacks a remaining
root, the rule joins it to the component of \(y\), which has one. This
proves the invariant, and after any addition every component has a root
in the remaining suffix.

At \(w\) the suffix has just one vertex. No component other than that of
\(w\) is possible. Every addition merged two components, so exactly \(d\)
edges were marked and a tree was obtained. All these marks belong to
\(C-a\). They constitute \(J_0\).

\phase{Assigning the labels}
A terminal \(y\) of a nontrivial \(F\)-path is not a root. If the preceding
edge of the scan was added on entry to \(y\), its enlarged component has
a root strictly later than \(y\). Thus the next edge, if present, cannot
be marked. We call the edges of \(J_0\) \emph{main marks}. At most one meets each such terminal.

Label \(J_0\) alternately \(\B,\D\) in scan order. Label each nontrivial
\(F\)-path alternately working backwards from its terminal, choosing the
first label to avoid any main mark there. The rest of the path lies in
\(X\) and the paths are vertex-disjoint. Adjacent main marks have opposite
labels. Hence each label class is a matching. Each selected edge of \(F\)
has stayed with its own index, so taking it as the unique mark there
gives all the required properties.
\end{proof}

\section{Three layers}\label{sec:three}

\begin{prop}\label{prop:three}
The edges of \(C_3\cp H\) admit a Hamilton decomposition into owners
\(0,\ldots,k,Z\). On cut \(\A\) the columns of owner \(i\), \(0\le i\le k\),
are the two ends of \(P_i\) in Proposition~\ref{prop:tree}, and those
of \(Z\) are \(V\setminus V(M)\).
\end{prop}

\begin{proof}
Give owner \(i\ne Z\) copies of \(P_i\) in layers 0 and 1, the
\(\A\)-verticals at their ends and the intact cycle \(H_i\) in layer 2.
This gives two disjoint circuits, one on layers 0 and 1 and one on layer 2.
Give \(Z\) both copies of \(M\) on layers 0 and 1, all remaining
\(\A\)-verticals and every vertical on \(\B\) and \(\D\). This partitions
the edges by the path and endpoint conditions of Proposition~\ref{prop:tree}.

At each mark \(xy\in J_i\) of label \(ab\), exchange the two copies
of \(xy\) in layers \(a,b\) held by \(i\) for the two verticals on cut
\(ab\) at \(x,y\) held by \(Z\). These copies are present because
\(xy\in E(P_i)\cap E(H_i)\). The marks are distinct and each cut label
is a matching, so all exchanges are available and preserve the edge
partition and degrees. Make the main exchanges in scan order, followed
by the others in any order. None affects \(\A\).

\phase{Owner \(Z\)}
To describe just this owner, start with one vertical triangle in each
column. For each \(xy\in M\), replace the two \(\A\)-verticals at \(x,y\)
by the copies of \(xy\) in layers 0 and 1. This gives exactly the initial
\(Z\) above. Now follow the exchanges for the marks. The full sequence
uses the edges of the tree \(M\cup J\) once each.

After any prefix there is one circuit on the columns of each component
of the subforest used so far. Indeed the next edge has ends in different
components. Its two required verticals are still present by the matching
condition on each cut, including \(\A\). Removing one from each circuit
leaves two paths which the horizontal pair joins into one circuit.
This proves the assertion by induction from the triangles. Thus the
final \(Z\) is Hamilton.

\phase{Owners \(1,\ldots,k\)}
The single exchange for each removes one horizontal edge from each
of its two circuits. The two verticals join the resulting paths into one
spanning circuit. No subsequent operation affects that owner.

\phase{Owner \(0\)}
View its initial state as three copies of \(C\), with the copies of \(a\)
in layers 0 and 1 replaced by the two \(\A\)-verticals at its ends.
This description holds even if \(a\notin M\).

After any nonempty prefix of the main exchanges, list the switched
edges of \(C\) cyclically starting with \(a\), labelled \(\A\).
The remaining labels alternate between \(\B\) and \(\D\) since
\(a\in E(U)\). Consequently consecutive labels differ, also across the
wrap. At each switched edge a single horizontal copy passes through in
the layer omitted by its label. At each end the other two layers are
joined by a vertical.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=.73cm,>=Stealth,font=\small]
  \foreach \h/\j in {0/0,1/1,2/2} {
    \node[anchor=east] at (-1.25,\h){layer \(\j\)};
    \foreach \p in {0,2,4,6} {\fill (\p,\h) circle (1.55pt);}
  }
  \draw[ink,very thick,rounded corners=1.5pt] (-1,2)--(6,2)--(6,1)--(0,1)--(0,0)--(7,0);
  \foreach \x in {1.15,3.15,5.15} {
    \draw[ink,very thick,->] (\x-.32,2)--(\x+.12,2);
    \draw[ink,very thick,->] (\x+.32,1)--(\x-.12,1);
    \draw[ink,very thick,->] (\x-.32,0)--(\x+.12,0);
  }
  \draw[ink,very thick,->] (-.93,2)--(-.26,2);
  \draw[ink,very thick,->] (6.2,0)--(6.88,0);
  \node[anchor=east] at (-.14,.5) {\(\A\)};
  \node[anchor=west] at (6.14,1.5) {\(\B\)};
  \node[above] at (0,2.14) {left end};
  \node[above] at (6,2.14) {right end};
\end{tikzpicture}
\caption{A segment of the main owner's circuit between switches labelled
\(\A\) and \(\B\). The common layer is traversed backwards. Relabelling
the three layers gives all other pairs of distinct labels.}\label{fig:three}
\end{figure}

Consider the vertex path between successive switched edges, including
the two ends facing each other. The pairs of layers joined at its ends
have precisely one common layer. Enter on the layer unpaired at the left,
traverse the path, return in the common layer and traverse it again in
the third layer (Figure~\ref{fig:three}). This joins the two through
edges and visits all three copies of the path. For adjacent switches
the path consists of a single vertex and the two verticals give exactly
the same connection. The intervening vertex paths partition \(V\), so
tracing them in cyclic order gives one Hamilton cycle after each nonempty
prefix. There is such a prefix because \(d\ge1\).
\end{proof}

\section{Insertion at the two endpoints}\label{sec:odd}

To use Lemma~\ref{lem:insert} at cut \(\A\), each owner \(i\ne Z\) needs
two paths covering \(V\), one starting at each end of \(P_i\). Simply
deleting an edge from each \(P_i\) would give no control over the forest
left for \(Z\). We obtain both requirements by a second application of
the pivot lemma.

\begin{lemma}\label{lem:second}
Let \(M,P_0,\ldots,P_k\) satisfy the edge and endpoint partitions of
Proposition~\ref{prop:tree}. Close each \(P_i\) with a new virtual edge
\(e_i^*\) between its endpoints. There is a matching
\(K\subseteq E(H)\setminus M\) such that
\begin{enumerate}
\item the edge copies in these cycles partition into \(K\) and spanning
paths \(Q_i\), with \(e_i^*\in E(Q_i)\) for every \(i\),
\item the endpoints of the \(Q_i\) are distinct and cover \(V(K)\), and
\item \(M\cup K\) is a spanning linear forest of even-length paths,
counting length in edges.
\end{enumerate}
\end{lemma}

\begin{proof}
Protect precisely the virtual edges. They form a matching on \(V(M)\).
Each can be parallel to an ordinary edge in a different index, and the
ordinary edges form exactly \(E(H)\setminus M\). Use
Lemma~\ref{lem:pivot} with fresh matching \(K\), initially empty.
With \(q\) unopened cycles, maintain the following description of
\(M\cup K\). There are \(q\) components consisting of a single \(M\)-edge,
called pending, and all other components are paths of even length,
including isolates. Initially \(q=s\).

Take an end \(c\) of a pending edge. It is free of \(K\) and has exactly
one protected incidence, whether its protected edge is in an unopened
cycle or in an old path. All unopened cycles are eligible. Hence at least
\(2q-1\) distinct partners are available. The mate of \(c\) in \(M\)
cannot be one, since the ordinary edge to it is absent and every virtual
edge is protected. The other pending edges have just \(2q-2\) endpoints.
Some partner therefore lies on an even path. Being free of \(K\), it is
an isolate or the end missing \(K\) on a nontrivial alternating path.

The new \(K\)-edge unites the pending edge and that path into a single
path of length two more than before. This gives the invariant for \(q-1\).
At termination all paths are even. The other conclusions follow from the
pivot conditions.
\end{proof}

\begin{prop}\label{prop:odd}
For all odd \(m\ge3\), \(C_m\cp H\) has a Hamilton decomposition of
rank \(s+1\).
\end{prop}

\begin{proof}
Start with Proposition~\ref{prop:three}. For \(i\ne Z\), remove the
distinguished copy \(e_i^*\) from \(Q_i\). The two remaining pieces
each have one end of \(P_i\) and one end of \(Q_i\). Direct each from
the former to the latter, allowing the two ends of a piece to coincide
at an isolate. The ordinary edges in these spanning forests partition
\(E(H)\setminus(M\cup K)\).

For \(Z\), direct each nontrivial path of \(M\cup K\) from its end
missing \(M\) to its end missing \(K\). These ends exist and are
distinct because the path alternates and is even. Each isolate misses
both matchings. The starts for \(Z\) are therefore \(V\setminus V(M)\)
and the ends are \(V\setminus V(K)\). The starts agree with the actual
cut \(\A\), all the end sets partition \(V\), and every edge of \(H\)
is used once. Apply Lemma~\ref{lem:insert}.
\end{proof}

\subsection{Pure rows and parity}
In Goel's insertion lemma~\cite[Lemma~6.1]{Goel}, the base has odd
length at least three and an unmodified pure row. In that formalism
\(s\) cycles each enter once at distinct columns forming a set \(S\).
A permutation moves every element of \(S\), with one vertex outside \(S\)
on each nontrivial orbit. Its arcs from \(S\) must be edges of \(H\), and
the complement of those arcs must split into spanning paths from each
point of \(S\) to its image. Our odd base has two arrivals per indexed
owner on \(\A\), and a virtual closure need not even be an edge of \(H\).
Lemma~\ref{lem:insert} instead uses a partition into forests at the cut.
All virtual copies have been removed before insertion.

There is a parity reason to allow this extra freedom. Suppose that \(H\)
is bipartite and \(m\) is odd. Then \(n\) is even since \(H\) is
Hamiltonian. In any Hamilton cycle of the product the number of horizontal
edges is even by projection to \(H\), and hence so is the total number of
vertical edges. The counts at any two neighboring cuts have the same
parity, by summing degrees in the layer between them. There are an odd
number of cuts, so every count is even. In particular a cycle crossing
each cut just once is impossible in this setting.

\section{Four layers and all even lengths}\label{sec:even}

Here we use the same selected forest \(F\) without the opening procedure.
The construction expands a product on fewer columns, in the spirit of
Stong~\cite[Proposition~1]{Stong}. We first give a decomposition with
specified vertical edges.

\begin{lemma}\label{lem:four}
Temporarily close the \(Y\)-path by the edge \(wu\), called the wrap edge.
The resulting \(C_4\cp C_L\) has a decomposition into a red and a blue
Hamilton cycle such that
\begin{enumerate}
\item the wrap copies in layers \(0,1\) are red, and those in \(2,3\) are blue,
\item on cut \(12\) only the vertical in column \(u\) is blue, and
\item at each \(y_j\) with \(j\ge2\) the vertical \(01\) is blue and \(23\)
is red.
\end{enumerate}
\end{lemma}

\begin{proof}
The following lists give the cases \(L=3,4\). In the lists only,
\(ij\) denotes column \(y_i\) in layer \(j\), with implicit return
to the start.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
\(L\)&Cycle&Vertex order\\
\midrule
3&Red&\texttt{00 01 21 22 23 13 03 02 12 11 10 20}\\
3&Blue&\texttt{00 10 13 12 22 02 01 11 21 20 23 03}\\
\addlinespace[2pt]
4&Red&\texttt{00 01 31 32 33 23 22 21 11 12 02 03 13 10 20 30}\\
4&Blue&\texttt{00 10 11 01 02 32 22 12 13 23 20 21 31 30 33 03}\\
\bottomrule
\end{tabular}
\end{center}
In each pair both lists visit all \(4L\) vertices. The consecutive
unordered pairs, including closure, are product edges, disjoint between
the two lists and hence all \(8L\) edges. The three conditions follow
by reading the indicated positions.

Insert two new columns \(p,q\) in that order between \(w\) and \(u\).
Write \(p_j\) for the copy of \(p\) in layer \(j\), and similarly for
\(q\). Replace the wrap edge in each layer by a path with the same old
ends, from the copy of \(w\) to the copy of \(u\). Use these internal
vertex lists.
\[
\begin{array}{ccl@{\qquad}ccl}
 \text{red}&0&p_0,q_0 &\text{blue}&2&p_2,q_2\\
 \text{red}&1&p_1,p_2,p_3,q_3,q_2,q_1
 &\text{blue}&3&p_3,p_0,p_1,q_1,q_0,q_3
\end{array}
\]
Each color visits all eight new vertices once. At both new columns
red uses \(12,23\) and blue uses \(30,01\). The four edges between
\(p\) and \(q\) occur once, red in layers 0 and 3 and blue in 1 and 2.
The outer links retain the old layer colors, including the new wrap
\(qu\). This verifies edge coverage and all three conditions for \(L+2\).
\end{proof}

\begin{prop}\label{prop:even}
For all even \(m\ge4\), \(C_m\cp H\) has a Hamilton decomposition of
rank \(s+1\).
\end{prop}

\begin{proof}
Begin with four layers. For each \(i>0\) let \(a_i\to b_i\) be the arc of
\(F\) selected from \(H_i\). Give owner \(i\) the spanning path
\(H_i-a_i b_i\) in all four layers. Join at \(b_i\) on cuts \(01,23\)
and at \(a_i\) on cuts \(12,30\). This is one Hamilton cycle, traversing
the path from \(a_i\) to \(b_i\) in layers 0 and 2 and in reverse in
layers 1 and 3.

No two such owners use the same vertical, since the tails are distinct
and the heads are distinct. At an internal vertex of a nontrivial
\(F\)-path they use all verticals. At its source in \(X\) they use just
\(12,30\), and at its terminal in \(Y\) just \(01,23\).

\phase{Extending red and blue}
In the two cycles of Lemma~\ref{lem:four}, replace each wrap copy by
the copy of \(U\) in its own layer. This adds \(X\) in layers 0 and 1
to red and in layers 2 and 3 to blue. If \(X\) is empty the wrap is
unchanged.

Every terminal \(t\) of a nontrivial \(F\)-path is some \(y_j\) with
\(j\ge2\). The vertical \(01\) there is blue and \(23\) is red. Both have
already been claimed by the indexed owners. Replace each of them in its
respective color by a detour. In one layer follow the \(F\)-path backwards
from \(t\) to its source, cross at that source and return along the path
in the other layer. Both required verticals at the source are available.

For each color these replacements preserve the old ends, have disjoint
interiors and use exactly the two copies of \(X\) missing in that color.
Thus red and blue are Hamilton. Together they use every copy of \(C\)
and of \(F\), which are exactly the remaining horizontal edges. In \(X\)
the only available verticals were the detour edges at sources. In \(Y\)
the indexed owners used just the pairs removed at terminals. This gives
the vertical partition as well, and there are \(k+2=s+1\) cycles.

\phase{Insertion}
On cut \(12\), owner \(i>0\) uses the column \(a_i\), blue uses just \(u\)
and red uses every remaining column. Give \(i\) the path
\(H_i-a_i b_i\) directed from \(a_i\) to \(b_i\), and give blue the path
\(C-uv\) from \(u\) to \(v\). Give red the reversed arcs of \(F\),
the arc \(v\to u\) and all remaining isolates. This is a spanning
linear forest since \(u,v\) miss \(F\). Its starts are the complement
of \(X\cup\{u\}\), and its ends the complement of
\(\{b_i:1\le i\le k\}\cup\{v\}\). The edges of \(F\) and \(uv\) left by
the other paths are exactly red's edges, also when \(k=0\). Lemma~\ref{lem:insert} now applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:odd} and~\ref{prop:even} treat every length
\(m\ge3\) and every \(s\ge1\). Applying them in each spanning part
of~\eqref{eq:reduction} proves the assertion.
\end{proof}

\section{An example on 27 vertices}\label{sec:example}

Take \(H=K_9\) on \(0,\ldots,8\). The example illustrates two points
where the proof uses the freedom to change pairings. The edge cut from
\(C\) does not enter \(M\), and every virtual closing edge is parallel to
an ordinary edge. Each string below is a vertex list. Only the \(H_i\)
are read cyclically. The subscript on a mark specifies its cut.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
\(i\)&\(H_i\)&\(P_i\)&\(J_i\)&\(Q_i\)\\
\midrule
0&\texttt{807162534}&\texttt{162534807}&\(25_{\B}\)&\texttt{176084352}\\
1&\texttt{810273645}&\texttt{463720158}&\(58_{\D}\)&\texttt{485107263}\\
2&\texttt{821304756}&\texttt{304571286}&\(03_{\B}\)&\texttt{630457128}\\
3&\texttt{832415067}&\texttt{506783142}&\(78_{\B}\)&\texttt{052416837}\\
\bottomrule
\end{tabular}
\end{center}
Here \(U=(1,7,0,8,4)\), and \(F\) consists of the paths
\(0\to3\) and \(7\to8\to5\), with isolates understood. Thus \(R=1\)
and the reserved root is \(1\). Pivot first at \(3\) and \(5\) to open
\(H_3,H_2\) by deleting \(32,56\), respectively. Pivot at \(4\) to open
\(H_1\) by deleting \(45\). The chain \(5,7\) leaves \(47\) unused.

The prescribed start at \(1\) deletes \(17\) from \(C\). The chain is now
\(7,3,5,8\). Figure~\ref{fig:pivot} shows the three affected sides of
the old paths. The edge \(17\) moves into path 2, \(13\) into path 3
and \(15\) into path 1. This gives
\[
           M=\{23,56,47,18\},\qquad J_0=\{25\}.
\]
In fact the two components of \(F\cup M\) have vertex sets
\(\{0,2,3\}\) and \(\{1,4,5,6,7,8\}\). The scan along \(1,6,2,5,3,4\)
first needs to merge at \(25\). The data yield five Hamilton cycles
of \(C_3\cp K_9\) by Proposition~\ref{prop:three}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.68cm,y=.75cm,>=Stealth,font=\small]
 \node at (3.0,1) {Before the last pivot};
 \node at (13.7,1) {After the last pivot};
 \newcommand{\pivotside}[4]{
   \begin{scope}[shift={(#1,#2)}]
    \draw[thin] (1,0)--(#3,0);
    \draw[ink,very thick] (0,0)--(1,0);
    \foreach \num [count=\j from 0] in {#4} {
      \ifnum\j=0
       \node[circle,fill=ink,text=white,inner sep=0pt,minimum size=4.4mm] at (\j,0){\num};
      \else
       \ifnum\j=#3
        \node[circle,draw=accent,thick,fill=white,inner sep=0pt,minimum size=4.4mm] at (\j,0){\num};
       \else
        \node[fill=white,inner sep=1.1pt] at (\j,0){\num};
       \fi
      \fi
    }
   \end{scope}
 }
 \pivotside{0}{0}{5}{1,3,0,4,5,7}
 \pivotside{10.7}{0}{5}{1,7,5,4,0,3}
 \pivotside{0}{-1}{6}{1,5,0,6,7,8,3}
 \pivotside{10.7}{-1}{6}{1,3,8,7,6,0,5}
 \pivotside{0}{-2}{2}{1,8,5}
 \pivotside{10.7}{-2}{2}{1,5,8}
 \foreach \row/\owner in {0/2,-1/3,-2/1} {
  \node[anchor=east] at (-.7,\row) {\(\owner\)};
  \draw[->,thin] (7.5,\row)--(9.25,\row);
 }
\end{tikzpicture}
\caption{Only the side that changes in each indexed path is shown, read
from the pivot (solid) to the current endpoint (circled). The other side
of that path stays fixed. The last unused edge is \(18\).}\label{fig:pivot}
\end{figure}

For insertion the four distinguished copies in \(Q_0,Q_1,Q_2,Q_3\) are
\(17,48,36,25\), respectively. Delete just those copies. The second
matching and the even path for \(Z\) are
\[
      K=\{02,13,78,46\},\qquad M\cup K=(0,2,3,1,8,7,4,6,5).
\]
The end \(0\) misses \(M\) and \(5\) misses \(K\). Thus the same data
give all odd lengths.

\section{Formal verification}\label{sec:formal}
The file \texttt{Bermond.lean} proves Theorem~\ref{thm:main} using
Lean~4.8.0~\cite{Lean} and mathlib v4.8.0~\cite{Mathlib}.
It uses the library's simple graphs on finite types and its Cartesian product.

A decomposition consists of indexed closed walks, each a cycle visiting
every vertex, with exactly one index per unordered edge. The theorem is named
\[
  \texttt{Bermond.hamiltonDecomposition\_boxProd}.
\]
The proof tracks vertex and edge multiplicities and includes the selection
argument below. It uses only propositional extensionality, choice and
quotient soundness as axioms. An equivalent formulation in
\texttt{Orders.lean} uses cyclic lists and adjacency relations.
The corollary \texttt{SmallRank.rankFour} in \texttt{SmallRank.lean}
gives five cycles for \(C_m\cp H\) whenever \(m\ge3\) and \(H\) has rank four.

The Lean kernel and Lean4Lean~\cite{Carneiro} each rechecked the main
theorem, the cyclic-list formulation and the rank-four corollary from
their compiled declarations. The
\href{https://github.com/leandrerutz/math-preprints/tree/main/bermond}{companion repository}
contains the Lean project, build instructions and a Python implementation.
The latter uses finite backtracking for Lemma~\ref{lem:select} and checks
the examples separately. The proof uses no computational search results.
We make no claim of polynomial running time.

\appendix
\section{An array lemma and the ordered selection}\label{sec:array}

For Lemma~\ref{lem:select} we adapt the matching-complex argument of
Aharoni, Berger, Kotlar and Ziv~\cite{ABKZ} to our ordered rows.

\subsection{Binary chains}
For a finite graph \(D\) let \(C_j(D)\) be the vector space over
\(\Ftwo\) with basis the independent sets of \(j\) vertices. We index by
size, so \(C_0(D)\) has the single basis element \(\varnothing\).
Put \(C_{-1}(D)=0\). Define the linear boundary operator on basis sets by
\[
  \partial S=\sum_{x\in S}\bigl(S\setminus\{x\}\bigr),
  \qquad \partial\varnothing=0 .
\]
Then \(\partial^2=0\) since double deletions occur twice. Say \(D\)
has property \(\mathcal P_h\) if for every \(0\le j<h\) and
\(z\in C_j(D)\) with \(\partial z=0\) there is a \(c\in C_{j+1}(D)\)
with \(\partial c=z\).

Property \(\mathcal P_0\) holds for every graph. If \(D\) has an isolated
vertex \(x\), all the properties hold. Indeed let \(T\) adjoin \(x\)
to a basis set missing it and send a basis set containing it to zero.
Then \(\partial T+T\partial=1\), by cancellation of the terms deleting
a vertex other than \(x\). Thus a chain with zero boundary is filled by
its image under \(T\).

\begin{lemma}\label{lem:delete}
Let \(xy\) be an edge of \(D\). Let \(D'\) delete just that edge, and
let \(D''\) remove \(x,y\) and all their neighbors. For \(h\ge1\),
if \(D'\) has \(\mathcal P_h\) and \(D''\) has \(\mathcal P_{h-1}\),
then \(D\) has \(\mathcal P_h\).
\end{lemma}

\begin{proof}
Given \(z\) as in the definition, first fill it in \(D'\), obtaining
\(\partial c=z\). The only terms of \(c\) that can fail to be independent
in \(D\) are those containing both \(x,y\). If none occur we are done.
Otherwise \(j\ge1\). These terms form \(\{x,y\}*a\), where \(*\)
adjoins the indicated vertices to every term and
\(a\in C_{j-1}(D'')\). In the boundary the terms still containing both
\(x,y\) are \(\{x,y\}*\partial a\). Since \(z\) has none,
\(\partial a=0\), automatically also when \(j=1\). As \(j-1<h-1\),
write \(a=\partial b\) in \(D''\). Replacing \(c\) by
\(c+\partial(\{x,y\}*b)\) cancels precisely the offending terms
without changing its boundary. This fills \(z\) in \(D\).
\end{proof}

\subsection{Cells and conflicts}
In a finite array with some positions occupied, let \(D\) be a graph
on the occupied cells. Conflicts (edges) may occur only within a row
or column. Any subset of these conflicts is allowed.

\begin{lemma}[Array bound]\label{lem:array}
If \(h\) distinct rows numbered \(1,\ldots,h\) have at least \(2h-i\)
occupied cells in row \(i\), then \(D\) has \(\mathcal P_h\). Additional
rows are allowed.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:delete} we may branch on any conflict. Deleting
the conflict leaves \(h\) unchanged. Removing its endpoints and their
neighbors decreases \(h\) by one. Both operations decrease the edge count.
Each branch need only reach \(h=0\), an isolate or a case already proved.

Induct on \(h\), the assertion for \(h=0\) being immediate. First choose
conflicts internal to row \(h\) while possible. If endpoints and neighbors
are removed, every earlier row loses at most two cells, in the two
affected columns. Its remaining size is at least \(2(h-1)-i\).
The induction hypothesis applies with the remnants of row \(h\) allowed
as extra cells.

Along the other branch we eventually delete all conflicts within row
\(h\), leaving at least \(h\) cells there. Pick one and choose its
incident conflicts until it becomes isolated or endpoints and neighbors
are removed. Such a removal cannot touch another cell of row \(h\).
The chosen cell has no neighbors in that row, and its opponent lies in
a different row in the same column, hence cannot conflict with a different
cell of row \(h\). Continue with another remaining cell in the row.
This forces an isolated vertex or at least \(h\) removals, as required.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:select}]
The case \(k=0\) is empty. For \(k>0\) use the ordered tails
\(x_1,\ldots,x_k\) as rows and \(V\) as columns. Put color \(i\) in
cell \((x_j,z)\) if \(x_jz\in E(H_i)\), \(i>0\), and the head \(z\)
is allowed in the lemma. The factorization and simplicity give at
most one entry per position. Put a conflict between every two distinct
cells sharing a row or column.

For a set \(I\) of \(h\ge1\) colors, retain only their cells to obtain
\(D_I\). In row \(j\) there were \(2h\) distinct neighbors in these
cycles. The forbidden vertices other than \(x_j\) are the \(j-1\) earlier
tails together with \(u,v\). For \(j=1\) the edge to \(u\) belongs to
\(C\), and for \(j>1\) the edge to \(x_{j-1}\) belongs to \(C\).
At most \(j\) neighbors are therefore lost. The first \(h\) rows give
\(\mathcal P_h\) for \(D_I\) by Lemma~\ref{lem:array}.

Construct chains \(c_I\in C_{|I|}(D_I)\) in increasing order of \(|I|\).
Take \(c_\varnothing\) to be the empty-set basis vector. For \(I\ne
\varnothing\) require
\begin{equation}\label{eq:color}
                    \partial c_I=\sum_{i\in I}c_{I\setminus\{i\}},
\end{equation}
viewing chains of smaller subarrays in \(D_I\). The right side has zero
boundary, by the initial convention for singletons and by double
cancellation otherwise. Property \(\mathcal P_{|I|}\) supplies \(c_I\).

Map each independent set to its color set if its colors are distinct
and to zero otherwise, extending linearly into the chains of the
edgeless graph on the colors. This map commutes with \(\partial\).
Indeed, in a set with repetitions a deletion can give distinct colors
only when there is a single repeated pair and all other colors are
distinct. The two successful deletions then have equal images and cancel.

The empty-set vector maps to itself. Inductively the image of \(c_I\)
for nonempty \(I\) is the basis vector \(I\), since that is the only
possible basis set of its size and its boundary, by~\eqref{eq:color},
is the nonzero sum of all its facets. Consequently some term for the
full color set uses each color once. Its \(k\) independent cells use
all the rows and distinct columns. They give the required arcs.
\end{proof}

\section*{Acknowledgements}
OpenAI Codex, credited here as
\emph{OpenAI GPT 6.3 Astra}, developed the proof from the proposed
research plan, wrote the Lean formalization and verification programs,
and drafted and revised the manuscript.

\end{document}